\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{algorithm}{section}
\numberwithin{equation}{section}

\newcommand{\Cf}{\mathrm{C}}
\newcommand{\Rb}{\mathrm{R}}
\newcommand{\like}{\operatorname{like}}
\newcommand{\Nb}{N}
\newcommand{\ut}{u}
\newcommand{\Zz}{\mathbb{Z}}
\newcommand{\cyc}{\mathcal{C}}
\newcommand{\quot}{Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\pat}{\sigma}
\newcommand{\Fv}{F}
\DeclareMathOperator{\tw}{tw}
\DeclareMathOperator{\crk}{cr}

\begin{document}

\title{A linear time algorithm for the fashion game\\
with many actions on cactus graphs}

\author{
Yuki Goto\thanks{Master's Program in Computer Science, Degree Programs in Systems
and Information Engineering, Graduate School of Science and Technology, University
of Tsukuba, Tsukuba, Ibaraki, Japan.
E-mail: \texttt{s2520617@u.tsukuba.ac.jp}}
\and
Yoshio Sano\thanks{Department of Computer Science, Institute of Systems and
Information Engineering, University of Tsukuba, Tsukuba, Ibaraki, Japan.
E-mail: \texttt{sano@cs.tsukuba.ac.jp}}
}

\date{}

\maketitle

\begin{abstract}
In the fashion game on a graph, every vertex is a player who chooses one of $k$ actions.
A conformist likes the neighbors that choose her action, and a rebel likes those that choose a different one.
Given a threshold function $\varphi$, we ask for an action profile under which every player $v$ has utility at least $\varphi(v)$.
On general graphs, this problem is NP-complete for every fixed $k\ge2$.
The utilities depend only on the agreement pattern, which records for each edge whether its endpoints agree.
A pattern comes from $k$ actions if and only if it is loopless and its quotient graph is $k$-colorable.
On a cactus graph this condition is local to each cycle.
This gives a linear time algorithm on cactus graphs, and in particular on trees and unicyclic graphs, for every $k\ge2$ and every $\varphi$.
On cactus graphs, the largest possible minimum utility $u_k$ is the same for all $k\ge3$ and is at least $-1$, and $u_3-2\le u_2\le u_3$.
All these bounds are attained.
\end{abstract}



\section{Introduction}\label{sec:intro}

The fashion game was proposed by Young~\cite{Young1998} and Jackson~\cite{Jackson2008}.
Cao and Yang~\cite{CaoYang2014} studied it rigorously as a network extension of Matching Pennies.
The players are the vertices of a graph, and each of them chooses one of $k$ actions.
A conformist likes the neighbors that choose her action, a rebel likes the neighbors that choose a different action, and the utility of a player is the number of neighbors she likes minus the number she dislikes.
Following~\cite{ShenLin2020,ShenLin2022,WangLin2024}, for a threshold function $\varphi$ we ask for a $\varphi$-$\mathrm{AP}(k)$, that is, an action profile under which every player $v$ has utility at least $\varphi(v)$.
The utility $u_k(G,T)$ of an instance is the largest integer $a$ for which an $a$-$\mathrm{AP}(k)$ exists (Section~\ref{sec:game}).
For $k=2$, an action profile is a pure Nash equilibrium if and only if it is a $0$-$\mathrm{AP}(2)$~\cite{CaoYang2014}, but for $k\ge3$ neither notion implies the other (Proposition~\ref{prop:pne}).
Wang and Lin~\cite{WangLin2024} call a $0$-$\mathrm{AP}(k)$ a pure Nash equilibrium for every $k$.
We keep the two notions apart.
Thus their results on pure Nash equilibria with $k\ge3$ actions are results on $0$-$\mathrm{AP}(k)$ in our terms.

Cao and Yang~\cite{CaoYang2014} proved, by a reduction from 3-SAT through a weighted version of the game, that deciding whether a pure Nash equilibrium exists is NP-complete for $k=2$, and they gave an efficient algorithm for trees.
Shen and Lin~\cite{ShenLin2020} proved that deciding whether an $a$-$\mathrm{AP}(2)$ exists is NP-complete for every fixed $a\ge-2$.
They also determined $u_2$ for paths, cycles, and complete graphs, and gave a linear time algorithm for trees and $a\in\{-1,0,1\}$, which are all the values of $u_2$ on trees.
Wang and Lin~\cite{WangLin2024} extended the hardness result and the formulas to every fixed $k\ge3$, by a reduction through defective colorings~\cite{CowenEtal1997}.
For rebel instances with $k=2$ and an arbitrary $\varphi$, Shen and Lin~\cite{ShenLin2022} gave an $O(n^3)$ time algorithm on outerplanar graphs.
For other aspects of the game, see~\cite{CaoEtal2013,CaoQinYangZhang2019,GuoWang2016,Sun2016,VanelliEtal2020,ZhangEtal2018}.
For $k\ge3$, the instances treated in previous work are those on paths, cycles, and complete graphs, and rebel instances on planar graphs~\cite{WangLin2024}.

We separate the problem into a local part and a global part.
The agreement pattern $\pat_\pi$ of an action profile $\pi$ records for each edge whether its endpoints choose the same action.
It determines every utility, independently of $k$ (Lemma~\ref{lem:local}).
A pattern is $k$-realizable, that is, equal to $\pat_\pi$ for some $\pi$ with $k$ actions, if and only if it is loopless and its quotient graph, obtained by contracting the agreement edges, is $k$-colorable (Theorem~\ref{thm:realize}).
The coloring condition always holds if $k\ge\tw(G)+1$ or if the circuit rank of $G$ is less than $k(k-1)/2$ (Corollaries~\ref{cor:tw} and~\ref{cor:crk}).
Both bounds are sharp, and neither corollary implies the other (Remark~\ref{rem:sharp}).
Under either condition, the utility does not change when more than $k$ actions are allowed (Corollary~\ref{cor:kindep}).
A cactus graph is a connected graph whose cycles are pairwise edge-disjoint.
On a cactus graph, the condition says that no cycle contains exactly one disagreement edge if $k\ge3$, and that every cycle contains an even number of them if $k=2$ (Theorem~\ref{thm:cactusrealize}).

Our main result is a linear time algorithm for cactus graphs.
For every type function, every $k\ge2$, and every threshold function $\varphi$, Algorithm~\ref{alg:cactus} decides in time $O(n)$ whether a cactus instance on $n$ vertices has a $\varphi$-$\mathrm{AP}(k)$, and it constructs one if it does (Theorem~\ref{thm:cactus}).
In particular, $u_k(G,T)$ can be computed in time $O(n)$ on cactus graphs (Corollary~\ref{cor:cactusutil}).
The algorithm generalizes that of~\cite{ShenLin2020} for trees.
On cactus graphs, which are outerplanar, it improves the running time $O(n^3)$ of the algorithm of~\cite{ShenLin2022} for rebel instances with $k=2$ on outerplanar graphs to $O(n)$.
Polynomial time on cactus graphs also follows from a routine dynamic program over tree decompositions, and the point of our algorithm is its linear running time (Remark~\ref{rem:whylinear}).

On cactus graphs, we also show that $u_k(G,T)=u_3(G,T)$ for every $k\ge3$, that $u_3(G,T)\ge-1$, and that $u_3(G,T)-2\le u_2(G,T)\le u_3(G,T)$ (Corollary~\ref{cor:kindep} and Theorems~\ref{thm:lower} and~\ref{thm:gap}).
These bounds are attained.
Wang and Lin~\cite[Section~4]{WangLin2024} noted that it is not known whether the lower bound of the utilities of hybrid instances strictly increases with $k$.
On cactus graphs, this lower bound is $-2$ for $k=2$ by~\cite[Theorems 2.3 and 2.6]{ShenLin2020}, and $-1$ for every $k\ge3$ by Theorem~\ref{thm:lower}.
Both values are attained by hybrid instances.
On outerplanar graphs, this lower bound is $-2$ for every $k\ge2$ (Remark~\ref{rem:outerplanar}).

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation and cactus graphs}\label{sec:graphs}

All graphs are finite, simple, and undirected.
For blocks, minors, and treewidth, we follow Diestel~\cite{Diestel}.
We write $\Nb_G(v)$ and $d_G(v)=|\Nb_G(v)|$ for the neighborhood and the degree of $v$, and we drop the subscript when the graph is clear.
We write $\delta(G)$, $\chi(G)$, and $\tw(G)$ for the minimum degree, the chromatic number, and the treewidth of $G$.
The \emph{circuit rank} $\crk(G)$ is $|E(G)|-|V(G)|$ plus the number of connected components of $G$.

A connected graph $G$ is a \emph{cactus graph} (also called a \emph{cactus}) if any two distinct cycles of $G$ share no edge.
Equivalently, every block of $G$ is a single vertex, a single edge, or a cycle.
We write $\cyc(G)$ for the set of cycles of $G$.
If $G$ is a cactus graph with at least two vertices, these cycles are exactly the blocks that are not bridges.
They are pairwise edge-disjoint, and any two of them share at most one vertex.
Trees are the cactus graphs with $\cyc(G)=\emptyset$, and connected unicyclic graphs are the cactus graphs with $|\cyc(G)|=1$.
Every cactus graph has treewidth at most $2$, since the treewidth of a graph is the maximum of the treewidths of its blocks, $\tw(K_2)=1$, and $\tw(C_\ell)=2$.

\subsection{The fashion game}\label{sec:game}

An \emph{instance of the fashion game} is a triple $(G,T,k)$ consisting of a graph $G$, a \emph{type function} $T\colon V(G)\to\{\Cf,\Rb\}$, and an integer $k\ge2$.
A vertex $v$ with $T(v)=\Cf$ is a \emph{conformist} and one with $T(v)=\Rb$ is a \emph{rebel}.
If $G$ is a cactus graph, we call $(G,T,k)$ a \emph{cactus instance}.
An \emph{action profile} is a map $\pi\colon V(G)\to\{1,2,\dots,k\}$.
Given an action profile $\pi$, the set of neighbors that $v$ \emph{likes} is
\[
  L(v,\pi)=\begin{cases}
  \{w\in \Nb(v): \pi(w)=\pi(v)\} & \text{if }T(v)=\Cf,\\[2pt]
  \{w\in \Nb(v): \pi(w)\neq\pi(v)\} & \text{if }T(v)=\Rb,
  \end{cases}
\]
and $D(v,\pi)=\Nb(v)\setminus L(v,\pi)$ is the set of neighbors that $v$ \emph{dislikes}.
The \emph{utility} of $v$ is $\ut_k(v,\pi,G,T)=|L(v,\pi)|-|D(v,\pi)|$, which equals $2|L(v,\pi)|-d(v)$.
The utility of the profile is $\ut_k(\pi,G,T)=\min_{v\in V(G)}\ut_k(v,\pi,G,T)$.
We abbreviate these to $\ut_k(v,\pi)$ and $\ut_k(\pi)$ when no confusion arises.

Let $\varphi\colon V(G)\to\Zz$.
An action profile $\pi$ is a \emph{$\varphi$-action profile on $k$ actions}, written $\varphi$-$\mathrm{AP}(k)$, if $\ut_k(v,\pi)\ge\varphi(v)$ for every $v\in V(G)$.
The instance is \emph{$\varphi$-satisfiable} if such a profile exists.
If $\varphi\equiv a$ for an integer $a$, we write $a$-$\mathrm{AP}(k)$ and say \emph{$a$-satisfiable}.
The \emph{utility} of the instance is
\[
  \ut_k(G,T)=\max\{a\in\Zz : (G,T,k)\text{ is }a\text{-satisfiable}\}
           =\max_{\pi}\ut_k(\pi,G,T).
\]

The following facts are in~\cite{ShenLin2020,WangLin2024}.

\begin{lemma}\label{lem:basic}
Let $(G,T,k)$ be an instance.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For every action profile $\pi$ and every vertex $v$, $\ut_k(v,\pi)\equiv d(v)\pmod 2$ and $-d(v)\le\ut_k(v,\pi)\le d(v)$.
  \item If $k\ge l\ge2$, then $\ut_k(G,T)\ge\ut_l(G,T)$.
    Moreover, $\ut_k(G,T)\le\delta(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows from $\ut_k(v,\pi)=2|L(v,\pi)|-d(v)$ and $0\le|L(v,\pi)|\le d(v)$.
For (b), every action profile on $l$ actions is one on $k$ actions, and (a) at a vertex of minimum degree gives $\ut_k(G,T)\le\delta(G)$.
\end{proof}

\subsection{Pure Nash equilibria}\label{sec:pne}

For an action profile $\pi$, a vertex $v$, and an action $i\in\{1,2,\dots,k\}$, we write $(\pi_{-v},i)$ for the action profile that agrees with $\pi$ on $V(G)\setminus\{v\}$ and assigns $i$ to $v$.
An action profile $\pi$ is a \emph{pure Nash equilibrium} if $\ut_k(v,\pi)\ge\ut_k(v,(\pi_{-v},i))$ for every $v\in V(G)$ and every $i\in\{1,2,\dots,k\}$, that is, if no player can increase her utility by changing only her own action.
The next proposition compares this notion with that of a $0$-$\mathrm{AP}(k)$.
Part~(b) is well known~\cite{CaoYang2014}.

\begin{proposition}\label{prop:pne}
Let $(G,T,k)$ be an instance.
For an action profile $\pi$, a vertex $v$, and $i\in\{1,2,\dots,k\}$, let $\nu_i(v,\pi)$ be the number of neighbors $w$ of $v$ with $\pi(w)=i$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item An action profile $\pi$ is a pure Nash equilibrium if and only if $\nu_{\pi(v)}(v,\pi)=\max_{1\le i\le k}\nu_i(v,\pi)$ for every conformist $v$ and $\nu_{\pi(v)}(v,\pi)=\min_{1\le i\le k}\nu_i(v,\pi)$ for every rebel $v$.
  \item If $k=2$, then an action profile is a pure Nash equilibrium if and only if it is a $0$-$\mathrm{AP}(2)$.
  \item For every $k\ge3$, there is an instance with $k$ actions that has a $0$-$\mathrm{AP}(k)$ but no pure Nash equilibrium, and there is an instance with $k$ actions that has a pure Nash equilibrium but no $0$-$\mathrm{AP}(k)$.
  \item For every $k\ge3$, there is an instance with $k$ actions that has two action profiles $\pi$ and $\pi'$ such that $\pi(v)=\pi(w)$ if and only if $\pi'(v)=\pi'(w)$ for every edge $vw$, and such that $\pi$ is a pure Nash equilibrium but $\pi'$ is not.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $v\in V(G)$ and $i\in\{1,2,\dots,k\}$.
The neighbors of $v$ choose the same actions under $(\pi_{-v},i)$ as under $\pi$.
Hence $\ut_k(v,(\pi_{-v},i))$ is $2\nu_i(v,\pi)-d(v)$ if $v$ is a conformist and $d(v)-2\nu_i(v,\pi)$ if $v$ is a rebel.
Since $(\pi_{-v},\pi(v))=\pi$, this proves (a).

(b) Let $k=2$, let $v\in V(G)$, and let $j\neq\pi(v)$.
Then $\nu_{\pi(v)}(v,\pi)+\nu_j(v,\pi)=d(v)$, and hence the condition of (a) at $v$ says that $\nu_{\pi(v)}(v,\pi)\ge d(v)/2$ if $v$ is a conformist and $\nu_{\pi(v)}(v,\pi)\le d(v)/2$ if $v$ is a rebel.
By the formulas in the proof of (a) with $i=\pi(v)$, in both cases this means $\ut_2(v,\pi)\ge0$.

(c) Let $k\ge3$.
By (a), a leaf $\ell$ of a star with center $v$ satisfies the condition of (a) if and only if $\pi(\ell)=\pi(v)$ when $\ell$ is a conformist and $\pi(\ell)\neq\pi(v)$ when $\ell$ is a rebel.

First, let $K_{1,4}$ have a rebel center $v$, conformist leaves $w_1,w_2$, and rebel leaves $w_3,w_4$.
The profile with $\pi(v)=\pi(w_1)=\pi(w_2)=1$ and $\pi(w_3)=\pi(w_4)=2$ gives $v$ utility $0$ and every leaf utility $1$.
Hence it is a $0$-$\mathrm{AP}(k)$.
Suppose that some $\pi$ is a pure Nash equilibrium.
By the condition at the leaves, $\pi(w_1)=\pi(w_2)=\pi(v)$ and $\pi(w_3),\pi(w_4)\neq\pi(v)$.
Thus $\nu_{\pi(v)}(v,\pi)=2$.
There are at least two actions other than $\pi(v)$, and only $w_3$ and $w_4$ choose such actions.
Hence one of these actions, say $i$, satisfies $\nu_i(v,\pi)\le1$.
This contradicts (a) at the rebel $v$.

Second, let $K_{1,3}$ have a conformist center $v$, a conformist leaf $u_1$, and rebel leaves $u_2,u_3$.
Under every action profile $\pi$, the utility of $v$ is $2\nu_{\pi(v)}(v,\pi)-3$, which is negative unless two leaves choose $\pi(v)$.
But then $u_2$ or $u_3$ chooses $\pi(v)$ and has utility $-1$.
Therefore there is no $0$-$\mathrm{AP}(k)$.
The profile with $\pi(v)=\pi(u_1)=1$, $\pi(u_2)=2$, and $\pi(u_3)=3$ is a pure Nash equilibrium by (a): the condition holds at every leaf, and it holds at $v$ since $\nu_i(v,\pi)=1$ for $i\le3$ and $\nu_i(v,\pi)=0$ for $i\ge4$.

(d) Let $\pi$ be the pure Nash equilibrium of the second instance in (c), and let $\pi'(v)=\pi'(u_1)=1$ and $\pi'(u_2)=\pi'(u_3)=2$.
The two endpoints of every edge choose the same action under $\pi'$ if and only if they choose the same action under $\pi$.
However, $\nu_2(v,\pi')=2>1=\nu_1(v,\pi')$.
Hence $\pi'$ is not a pure Nash equilibrium by (a).
\end{proof}

\subsection{Agreement patterns}\label{sec:pattern}

Let $\like(\Cf)=0$ and $\like(\Rb)=1$.
An \emph{agreement pattern} of $G$ is a map $\pat\colon E(G)\to\{0,1\}$.
An edge $e$ with $\pat(e)=0$ is an \emph{agreement edge} and one with $\pat(e)=1$ is a \emph{disagreement edge}.
For a vertex $v$ and $s\in\{0,1\}$ let $\eps_v(s)=+1$ if $s=\like(T(v))$ and $\eps_v(s)=-1$ otherwise.
A vertex $v$ is \emph{pleased} by an incident edge $e$ if $\eps_v(\pat(e))=+1$, and \emph{displeased} otherwise.
Let $\ut_\pat(v)=\sum_{e}\eps_v(\pat(e))$, the sum being over the edges $e$ of $G$ incident with $v$.
For an action profile $\pi$ let $\pat_\pi$ be the pattern with $\pat_\pi(vw)=0$ if $\pi(v)=\pi(w)$ and $\pat_\pi(vw)=1$ otherwise.

\begin{lemma}\label{lem:local}
For every action profile $\pi$ of $(G,T,k)$ and every $v\in V(G)$, $\ut_k(v,\pi)=\ut_{\pat_\pi}(v)$.
\end{lemma}

\begin{proof}
Let $w\in \Nb(v)$ and $e=vw$.
Then $w\in L(v,\pi)$ if and only if $\pat_\pi(e)=\like(T(v))$: for $T(v)=\Cf$ both conditions mean $\pi(w)=\pi(v)$, and for $T(v)=\Rb$ both mean $\pi(w)\neq\pi(v)$.
Hence $w$ contributes $\eps_v(\pat_\pi(e))$ to $\ut_k(v,\pi)$.
\end{proof}

Thus the utilities depend on $\pi$ only through $\pat_\pi$, and not on $k$.
By Proposition~\ref{prop:pne}~(d), no such statement holds for pure Nash equilibria when $k\ge3$.

Let $\pat$ be an agreement pattern of $G$.
Let $G_\pat$ be the spanning subgraph of $G$ whose edges are the agreement edges, and let $\mathcal{P}(\pat)$ be the partition of $V(G)$ into the vertex sets of the connected components of $G_\pat$.
We call the parts of $\mathcal{P}(\pat)$ \emph{agreement classes}, and we write $[v]$ for the class of $v$.
The \emph{quotient graph} $\quot(\pat)$ is the simple graph with vertex set $\mathcal{P}(\pat)$ in which two distinct classes are adjacent if and only if some disagreement edge of $G$ joins them.
The pattern $\pat$ is \emph{loopless} if no disagreement edge has both endpoints in one agreement class.
If we contract every agreement class to a single vertex and keep all disagreement edges, then a disagreement edge becomes a loop if and only if its endpoints lie in one agreement class.
Thus $\pat$ is loopless if and only if no loop arises.
Deleting the loops and merging parallel edges, we obtain $\quot(\pat)$.
Since every agreement class induces a connected subgraph of $G$, the graph $\quot(\pat)$ is a minor of $G$.

For $k\ge2$, we call an agreement pattern $\pat$ of $G$ \emph{$k$-realizable} if $\pat=\pat_\pi$ for some action profile $\pi\colon V(G)\to\{1,2,\dots,k\}$.

\begin{theorem}\label{thm:realize}
Let $\pat$ be an agreement pattern of $G$ and let $k\ge2$.
Then $\pat$ is $k$-realizable if and only if
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\pat$ is loopless, and
  \item $\chi(\quot(\pat))\le k$.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose $\pat_\pi=\pat$.
The endpoints of an agreement edge have the same action.
Hence $\pi$ is constant on every agreement class, and we write $\pi([v])$ for that value.
If a disagreement edge $vw$ had $[v]=[w]$, we would get $\pi(v)=\pi(w)$, which contradicts $\pat_\pi(vw)=1$.
This proves (i).
If $[v]$ and $[w]$ are adjacent in $\quot(\pat)$, then a disagreement edge joins them, and hence $\pi([v])\neq\pi([w])$.
Therefore $[v]\mapsto\pi([v])$ is a proper coloring of $\quot(\pat)$ with at most $k$ colors, which is (ii).

Conversely, assume (i) and (ii), let $f$ be a proper coloring of $\quot(\pat)$ with colors in $\{1,2,\dots,k\}$, and put $\pi(v)=f([v])$.
If $vw$ is an agreement edge, then $[v]=[w]$ and $\pi(v)=\pi(w)$.
If $vw$ is a disagreement edge, then $[v]\neq[w]$ by (i), these classes are adjacent in $\quot(\pat)$, and thus $\pi(v)=f([v])\neq f([w])=\pi(w)$.
Hence $\pat_\pi=\pat$.
\end{proof}

By Lemma~\ref{lem:local} and Theorem~\ref{thm:realize}, we may forget action profiles.

\begin{corollary}\label{cor:reform}
Let $(G,T,k)$ be an instance and let $\varphi\colon V(G)\to\Zz$.
Then $(G,T,k)$ is $\varphi$-satisfiable if and only if there is a $k$-realizable agreement pattern $\pat$ of $G$ with $\ut_\pat(v)\ge\varphi(v)$ for all $v\in V(G)$.
\end{corollary}

\subsection{Graphs of small treewidth or small circuit rank}\label{sec:twcr}

Since the quotient graph of every agreement pattern of $G$ is a minor of $G$, condition~(ii) of Theorem~\ref{thm:realize} holds automatically if the treewidth or the circuit rank of $G$ is small compared with $k$.

\begin{corollary}\label{cor:tw}
Let $G$ be a graph with $\tw(G)\le\tau$ and let $k\ge\tau+1$.
Then an agreement pattern of $G$ is $k$-realizable if and only if it is loopless.
\end{corollary}

\begin{proof}
Necessity is condition (i) of Theorem~\ref{thm:realize}.
For sufficiency, note that $\quot(\pat)$ is a minor of $G$ and that treewidth is minor-monotone.
Hence $\tw(\quot(\pat))\le\tau$.
A graph of treewidth at most $\tau$ is $\tau$-degenerate, and hence $(\tau+1)$-colorable.
Therefore $\chi(\quot(\pat))\le\tau+1\le k$.
\end{proof}

\begin{lemma}\label{lem:crk}
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If $H'$ is a minor of a graph $H$, then $\crk(H')\le\crk(H)$.
  \item If $H$ is a graph and $t\ge3$ is an integer with $\chi(H)\ge t$, then $\crk(H)\ge(t-1)(t-2)/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) It suffices to consider a single deletion or contraction.
Deleting an edge decreases $|E|$ by $1$ and increases the number of components by $0$ or $1$.
Hence $\crk$ drops by $1$ or stays the same.
Deleting an isolated vertex decreases both $|V|$ and the number of components by $1$.
Thus $\crk$ is unchanged.
Deleting an arbitrary vertex is the deletion of its incident edges followed by the deletion of an isolated vertex.
Contracting an edge decreases both $|E|$ and $|V|$ by $1$ and does not change the number of components.
The subsequent removal of parallel edges is a deletion of edges.

(b) Since $\chi(H)\ge t$, the graph $H$ has a \emph{$t$-critical} subgraph $H^*$, that is, a subgraph with $\chi(H^*)=t$ all of whose proper subgraphs have smaller chromatic number.
A $t$-critical graph is connected and has minimum degree at least $t-1$ (see~\cite{Diestel}).
In particular, $p=|V(H^*)|\ge t$.
Hence
\[
  \crk(H^*)=|E(H^*)|-p+1\;\ge\;\frac{p(t-1)}{2}-p+1=\frac{p(t-3)}{2}+1
  \;\ge\;\frac{t(t-3)}{2}+1=\frac{(t-1)(t-2)}{2},
\]
where the second inequality uses $t\ge3$.
By (a), $\crk(H)\ge\crk(H^*)$.
\end{proof}

\begin{corollary}\label{cor:crk}
Let $G$ be a graph and let $k\ge2$ be an integer with $\crk(G)<k(k-1)/2$.
Then an agreement pattern of $G$ is $k$-realizable if and only if it is loopless.
\end{corollary}

\begin{proof}
Necessity is condition (i) of Theorem~\ref{thm:realize}.
For sufficiency, $\quot(\pat)$ is a minor of $G$, and hence $\crk(\quot(\pat))\le\crk(G)<k(k-1)/2$ by Lemma~\ref{lem:crk}~(a).
If we had $\chi(\quot(\pat))\ge k+1$, then Lemma~\ref{lem:crk}~(b) with $t=k+1\ge3$ would give $\crk(\quot(\pat))\ge k(k-1)/2$.
Therefore $\chi(\quot(\pat))\le k$.
\end{proof}

\begin{remark}\label{rem:sharp}
Corollaries~\ref{cor:tw} and~\ref{cor:crk} are sharp.
Indeed, $K_{k+1}$ has treewidth $k$ and circuit rank $k(k-1)/2$.
Its pattern in which every edge is a disagreement edge is loopless, but its quotient graph is $K_{k+1}$.
Hence this pattern is not $k$-realizable.
Neither corollary implies the other.
Corollary~\ref{cor:tw} applies with $k=3$ to every outerplanar graph, whatever its circuit rank.
Conversely, let $V_8$ be the Wagner graph, that is, the cycle $v_0v_1\cdots v_7v_0$ together with the four chords $v_iv_{i+4}$.
It has circuit rank $12-8+1=5<6$ and treewidth $4$.
Indeed, $V_8$ is a minimal forbidden minor for treewidth at most $3$~\cite{ArnborgEtal1990}.
Hence $\tw(V_8)\ge4$, and $\tw(V_8)\le\tw(V_8-v)+1\le4$ for every vertex $v$.
Thus, by Corollary~\ref{cor:crk}, every loopless pattern of $V_8$ is $4$-realizable, whereas Corollary~\ref{cor:tw} applies to $V_8$ only when $k\ge5$.
\end{remark}

\begin{corollary}\label{cor:kindep}
Let $G$ be a graph and let $k\ge2$ be an integer with $\tw(G)<k$ or $\crk(G)<k(k-1)/2$.
Then for every type function $T$ of $G$, every $\varphi\colon V(G)\to\Zz$, and every $k'\ge k$, the instance $(G,T,k')$ is $\varphi$-satisfiable if and only if $(G,T,k)$ is.
In particular $\ut_{k'}(G,T)=\ut_k(G,T)$.
\end{corollary}

\begin{proof}
If $\tw(G)<k$, then Corollary~\ref{cor:tw} with $\tau=\tw(G)$ applies to $k$ and to $k'$.
If $\crk(G)<k(k-1)/2$, then also $\crk(G)<k'(k'-1)/2$, and Corollary~\ref{cor:crk} applies to $k$ and to $k'$.
In both cases, the $k$-realizable patterns and the $k'$-realizable patterns are exactly the loopless ones.
Hence the claim follows from Corollary~\ref{cor:reform}.
\end{proof}

For example, $\ut_k(G,T)=\ut_2(G,T)$ for every forest $G$ and every $k\ge2$, and $\ut_k(G,T)=\ut_3(G,T)$ for every outerplanar graph $G$ and every $k\ge3$.
The graph $K_{k+1}$ of Remark~\ref{rem:sharp} shows that the assumption cannot be weakened to $\tw(G)\le k$ or to $\crk(G)\le k(k-1)/2$.
Indeed, let all its vertices be rebels.
Then $\ut_{k+1}(K_{k+1},T)=k$.
On the other hand, under every action profile with $k$ actions, two vertices share an action, and each of them has utility at most $(k-1)-1$.
Therefore $\ut_k(K_{k+1},T)\le k-2$.

\subsection{Agreement patterns on cactus graphs}\label{sec:cacti}

For a pattern $\pat$ and a cycle $C$ of $G$ let $m_C(\pat)=|\{e\in E(C):\pat(e)=1\}|$.

\begin{theorem}\label{thm:cactusrealize}
Let $G$ be a cactus graph and let $\pat$ be an agreement pattern of $G$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $\pat$ is loopless if and only if $m_C(\pat)\neq1$ for every $C\in\cyc(G)$.
  \item If $k\ge3$, then $\pat$ is $k$-realizable if and only if $m_C(\pat)\neq1$ for every $C\in\cyc(G)$.
  \item $\pat$ is $2$-realizable if and only if $m_C(\pat)$ is even for every $C\in\cyc(G)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $m_C(\pat)=1$ for a cycle $C$ with unique disagreement edge $e=vw$, then $C-e$ is a $v$--$w$ path of agreement edges.
Hence $[v]=[w]$, and $\pat$ is not loopless.
Conversely, if some disagreement edge $e=vw$ has a $v$--$w$ path $P$ of agreement edges, then $P+e$ is a cycle of $G$.
It lies in a single block, which is a cycle $C\in\cyc(G)$ since $G$ is a cactus graph.
A block that is a cycle and contains a cycle is equal to it.
Thus $P+e=C$ and $m_C(\pat)=1$.

(b) A cactus graph has treewidth at most $2$.
Hence (b) follows from Corollary~\ref{cor:tw} and (a).

(c) Identify $\{1,2\}$ with $\Zz/2\Zz$.
With two actions, $\pat_\pi=\pat$ means that $\pi(v)+\pi(w)\equiv\pat(vw)\pmod 2$ for every edge $vw$.
If such a $\pi$ exists, the sum of $\pat$ along every cycle is even.
Conversely, suppose that the sum of $\pat$ along every cycle is even.
Choose a spanning forest $F$ of $G$, fix $\pi$ arbitrarily at one vertex of each component, and propagate the values along $F$.
Then every edge of $F$ satisfies its equation.
Every other edge $e$ satisfies its equation as well, since the fundamental cycle of $e$ with respect to $F$ has an even sum.
For a cactus graph, the cycles of $G$ are exactly the members of $\cyc(G)$.
Thus the condition reads: $m_C(\pat)$ is even for every $C\in\cyc(G)$.
\end{proof}

In particular, if $G$ is a tree, then $\cyc(G)=\emptyset$, and by (b) and (c) every agreement pattern of $G$ is $k$-realizable for every $k\ge2$.

Loopless patterns correspond to multicuts.
A \emph{decomposition} of $G$ is a partition of $V(G)$ into sets that induce connected subgraphs.
A pattern $\pat$ is loopless if and only if its disagreement edges are exactly the edges that join different parts of some decomposition of $G$, and then this decomposition is the partition into agreement classes.
A set $M$ of edges of $G$ is called a \emph{multicut} if no cycle of $G$ contains exactly one edge of $M$.
It is known that the multicuts are exactly the sets of edges that join different parts of a decomposition~\cite{ChopraRao1993},~\cite[Definition~2 and Lemma~2]{HornakovaEtal2017}.
Hence a pattern of any graph is loopless if and only if no cycle contains exactly one disagreement edge, and Theorem~\ref{thm:cactusrealize}~(a) is the case of cactus graphs.

This characterization of loopless patterns is also a theorem of Davis~\cite{Davis1967} on signed graphs.
If we regard the agreement edges as positive and the disagreement edges as negative, then $\pat$ is loopless if and only if the resulting signed graph is \emph{clusterable}, that is, $V(G)$ has a partition such that every positive edge joins two vertices in the same part and every negative edge joins two vertices in different parts.
Davis proved that a signed graph is clusterable if and only if no cycle has exactly one negative edge.
In these terms, Theorem~\ref{thm:realize} characterizes the signed graphs whose vertex set has a partition into at most $k$ parts such that every positive edge joins two vertices in the same part and every negative edge joins two vertices in different parts.

Theorem~\ref{thm:realize} adds condition~(ii), which depends on the number of actions, and Theorem~\ref{thm:cactusrealize}~(b) and~(c) show that on a cactus graph both conditions can be checked on each cycle separately.

For the algorithm we encode the admissible values of $m_C$ as follows.
We define the \emph{class} $\mu(m)$ of an integer $m\ge0$ by
\begin{equation}\label{eq:mclass}
  \mu(0)=0,\qquad \mu(1)=1,\qquad
  \mu(m)=2 \text{ if } m\ge2 \text{ is even},\qquad
  \mu(m)=3 \text{ if } m\ge3 \text{ is odd}.
\end{equation}
A class $q\in\{0,1,2,3\}$ is \emph{$k$-admissible} if $q\in\{0,2,3\}$ when $k\ge3$ and if $q\in\{0,2\}$ when $k=2$.
An integer $m\ge0$ is $k$-admissible if $\mu(m)$ is.
By Theorem~\ref{thm:cactusrealize}, a pattern on a cactus graph is $k$-realizable if and only if $m_C(\pat)$ is $k$-admissible for every cycle $C$.
Moreover,
\begin{equation}\label{eq:mupdate}
  \mu(m+s)=\mu(\mu(m)+s)\quad\text{for every integer } m\ge0
  \text{ and every } s\in\{0,1\}.
\end{equation}
Indeed, this is clear if $m\le1$ or $s=0$.
If $m\ge2$ and $s=1$, then $m+1$ and $\mu(m)+1$ are at least $3$ and have the same parity.

\section{Main results}\label{sec:main}

We give a linear time algorithm for cactus graphs in Section~\ref{sec:alg} and bounds on the utilities of cactus instances in Section~\ref{sec:bounds}.

\subsection{A linear time algorithm}\label{sec:alg}

We use the word RAM model of computation.
In this model, for an input graph with $n$ vertices, every integer of absolute value at most $n$ fits in one machine word, and arithmetic operations and comparisons on machine words take constant time.
We assume that $k$ and every value $\varphi(v)$ also fit in one machine word.
By Lemma~\ref{lem:basic}~(a), we may replace each value $\varphi(v)$ by the nearest integer in the interval $[-d(v),d(v)+1]$, since a larger value of $\varphi(v)$ makes the instance infeasible and a smaller one makes the condition at $v$ void.
This takes constant time for each vertex.
Our algorithm uses $k$ only to distinguish the cases $k=2$ and $k\ge3$, and it outputs actions in $\{1,2,3\}$.

Let $G$ be a cactus graph with a type function $T$, let $k\ge2$, and let $\varphi\colon V(G)\to\Zz$.
Fix a root $r\in V(G)$.
For a block $B$, the \emph{top} $t(B)$ is the vertex of $B$ nearest to $r$.
It is unique, since every path from $r$ to a vertex of $B$ enters $B$ through the same vertex.
If $r\in V(B)$, then $t(B)=r$.
A block $B$ with at least two vertices is a \emph{child block} of $v$ if $t(B)=v$.
Thus every child block is a bridge or a cycle.
For $v\in V(G)$ let $D(v)$ be the set of vertices $x$ such that every $x$--$r$ path in $G$ passes through $v$, and let $G_v$ be the subgraph of $G$ induced by $D(v)$.
Thus $v\in D(v)$ and $G_r=G$.
Moreover, every vertex $x\neq v$ of $G_v$ has all its neighbors in $G_v$: if a neighbor $y$ of $x$ had a $y$--$r$ path avoiding $v$, then $x$ would also have such a path.
Let $\Fv(v)$ be the maximum of $\sum_{e\in E(G_v),\,e\ni v}\eps_v(\pat(e))$ over the patterns $\pat$ on $E(G_v)$ with the following two properties: $\ut_\pat(w)\ge\varphi(w)$ for every $w\in V(G_v)\setminus\{v\}$, and $m_C(\pat)$ is $k$-admissible for every cycle $C$ of $G_v$.
If there is no such pattern, let $\Fv(v)=-\infty$.

\begin{algorithm}[!t]
\caption{$\varphi$-$\mathrm{AP}(k)$ on a cactus graph}\label{alg:cactus}
\begin{algorithmic}[1]
\Require a cactus graph $G$ with a root $r$, a type function $T$, an integer $k\ge2$, and
         $\varphi\colon V(G)\to\Zz$
\Ensure a $\varphi$-$\mathrm{AP}(k)$ of $(G,T,k)$, or \textsc{No}
\State compute the blocks of $G$, their tops, and a breadth-first search tree of
       $G$ with root $r$ and its order of vertices
\For{$v\in V(G)$ in the reverse of this order}
   \State $\Fv(v)\gets0$
   \ForAll{child blocks $B$ of $v$}
      \If{$B$ is a bridge $vw$}
         \State $c\gets c(v,w)$ as in \eqref{eq:bridge2}, and if $c\ne-\infty$, let
                $\pat(vw)$ be a label that attains it
      \Else\Comment{$B$ is a cycle $v=z_0z_1\cdots z_{\ell-1}v$}
         \State $c\gets-\infty$
         \For{$(\alpha,\beta)\in\{0,1\}^2$}\Comment{$\alpha=s_0$, $\beta=s_{\ell-1}$}
            \State $S\gets\{(\alpha,\mu(\alpha))\}$
            \For{$i=1,\dots,\ell-1$}
               \State $S\gets$ the set of pairs $(s',\mu(q+s'))$ with $(s,q)\in S$
                      and $s'\in\{0,1\}$ such that
                      $\Fv(z_i)+\eps_{z_i}(s)+\eps_{z_i}(s')\ge\varphi(z_i)$, where
                      $s'=\beta$ if $i=\ell-1$
            \EndFor
            \If{$S$ contains a state $(s,q)$ with $q$ $k$-admissible \textbf{and}
                $\eps_v(\beta)+\eps_v(\alpha)>c$}
               \State $c\gets\eps_v(\beta)+\eps_v(\alpha)$, and record labels
                      $s_0,\dots,s_{\ell-1}$ on $E(B)$ that lead to such a state
            \EndIf
         \EndFor
      \EndIf
      \If{$c=-\infty$} \Return \textsc{No} \EndIf
      \State $\Fv(v)\gets\Fv(v)+c$
   \EndFor
\EndFor
\If{$\Fv(r)<\varphi(r)$} \Return \textsc{No} \EndIf
\State let $\pat$ be the pattern on $E(G)$ formed by the recorded labels
\If{$k=2$}
   \State put $\pi(r)\gets1$, and for each vertex $w\ne r$ in the order of line~1,
          with parent $v$ in the tree of line~1, put $\pi(w)\gets\pi(v)$ if
          $\pat(vw)=0$ and $\pi(w)\gets3-\pi(v)$ if $\pat(vw)=1$
\Else
   \State compute the agreement classes and $\quot(\pat)$, color $\quot(\pat)$
          greedily with colors in $\{1,2,3\}$ in the reverse of a $2$-degeneracy order,
          and let
          $\pi(v)$ be the color of $[v]$
\EndIf
\State \Return $\pi$
\end{algorithmic}
\end{algorithm}

\begin{lemma}\label{lem:cactusRec}
Let $v\in V(G)$.
Then $\Fv(v)=\sum_{B} c(v,B)$, the sum being over the child blocks $B$ of $v$ (in particular, $\Fv(v)=0$ if $v$ has none), where $c(v,B)$ is defined below.
Here $\max\emptyset=-\infty$ and $x+(-\infty)=-\infty$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If $B$ is a bridge $vw$, then $c(v,B)=c(v,w)$, where
  \begin{equation}\label{eq:bridge}
    c(v,w)=\max\bigl\{\eps_v(s)\;:\;s\in\{0,1\},\
           \Fv(w)+\eps_w(s)\ge\varphi(w)\bigr\},
  \end{equation}
  that is,
  \begin{equation}\label{eq:bridge2}
    c(v,w)=\begin{cases}
     +1 & \text{if } T(v)=T(w) \text{ and } \Fv(w)\ge\varphi(w)-1,\\
     +1 & \text{if } T(v)\neq T(w) \text{ and } \Fv(w)\ge\varphi(w)+1,\\
     -1 & \text{if } T(v)\neq T(w) \text{ and } \varphi(w)-1\le\Fv(w)\le\varphi(w),\\
     -\infty & \text{otherwise.}
    \end{cases}
  \end{equation}
  \item If $B$ is a cycle $v=z_0z_1\cdots z_{\ell-1}v$, then $c(v,B)$ is the maximum of $\eps_v(s_{\ell-1})+\eps_v(s_0)$ over all $(s_0,\dots,s_{\ell-1})\in\{0,1\}^{\ell}$ such that $\Fv(z_i)+\eps_{z_i}(s_{i-1})+\eps_{z_i}(s_i)\ge\varphi(z_i)$ for $i=1,\dots,\ell-1$ and $\sum_{i=0}^{\ell-1}s_i$ is $k$-admissible.
    Here $s_i$ stands for the label of the edge $z_iz_{i+1}$, where $z_\ell=z_0=v$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $v$ has no child block, then $G_v$ consists of $v$ alone, and $\Fv(v)=0$.
Otherwise, for a child block $B$ of $v$, let $H_B$ be the union of $B$ and of the graphs $G_w$ for $w\in V(B)\setminus\{v\}$.
These graphs are pairwise edge-disjoint, their union is $G_v$, and any two of them meet only in $v$.
Hence the sum defining $\Fv(v)$ splits over the blocks, the constraint at a vertex $w\neq v$ concerns a single $H_B$, and every cycle of $G_v$ lies in a single $H_B$.
Therefore it suffices to prove the following for each child block $B$.
Consider the patterns $\pat$ on $E(H_B)$ that satisfy the constraints at the vertices of $H_B$ other than $v$ and the conditions on the cycles of $H_B$.
Then the maximum of $\sum_{e\in E(B),\,e\ni v}\eps_v(\pat(e))$ over these patterns is $c(v,B)$.

(a) Let $B$ be a bridge $vw$.
A pattern on $E(H_B)$ consists of a label $s=\pat(vw)$ and a pattern $\pat_w$ on $E(G_w)$, which can be chosen independently.
The objective is $\eps_v(s)$.
The constraints at the vertices of $G_w$ other than $w$ and the conditions on the cycles of $G_w$ involve only $\pat_w$.
The constraint at $w$ reads $\ut_{\pat_w}(w)+\eps_w(s)\ge\varphi(w)$, where $\ut_{\pat_w}(w)$ is computed in $G_w$.
Hence, for a fixed $s$, a suitable $\pat_w$ exists if and only if $\Fv(w)+\eps_w(s)\ge\varphi(w)$, and this gives \eqref{eq:bridge}.
For \eqref{eq:bridge2}, note that $\eps_v(s)=\eps_w(s)$ if $T(v)=T(w)$, and $\eps_v(s)=-\eps_w(s)$ otherwise.
Suppose first that $T(v)=T(w)$.
Then the label $\like(T(v))$ gives $+1$ to both $v$ and $w$, and it is feasible if and only if $\Fv(w)\ge\varphi(w)-1$.
The other label gives $-1$ to both, and it requires the stronger condition $\Fv(w)\ge\varphi(w)+1$.
Suppose next that $T(v)\neq T(w)$.
Then the label $\like(T(v))$ gives $+1$ to $v$ and $-1$ to $w$, and it is feasible if and only if $\Fv(w)\ge\varphi(w)+1$.
The other label gives $-1$ to $v$ and $+1$ to $w$, and it is feasible if and only if $\Fv(w)\ge\varphi(w)-1$.

(b) Let $B$ be a cycle.
A pattern on $E(H_B)$ consists of the labels $s_0,\dots,s_{\ell-1}$ on $E(B)$ and of patterns $\pat_i$ on the sets $E(G_{z_i})$, $1\le i\le\ell-1$, which can be chosen independently.
The objective is $\eps_v(s_{\ell-1})+\eps_v(s_0)$, since the edges of $B$ at $v$ are $z_{\ell-1}v$ and $vz_1$.
The edges of $H_B$ at $z_i$ are those of $G_{z_i}$ and the two edges $z_{i-1}z_i$ and $z_iz_{i+1}$ of $B$.
Hence the constraint at $z_i$ reads $\ut_{\pat_i}(z_i)+\eps_{z_i}(s_{i-1})+\eps_{z_i}(s_i)\ge\varphi(z_i)$, where $\ut_{\pat_i}(z_i)$ is computed in $G_{z_i}$.
The constraints at the other vertices of $G_{z_i}$ and the conditions on the cycles of $G_{z_i}$ involve only $\pat_i$.
Fix the labels.
As in (a), a pattern $\pat_i$ that satisfies all these constraints and conditions exists if and only if $\Fv(z_i)+\eps_{z_i}(s_{i-1})+\eps_{z_i}(s_i)\ge\varphi(z_i)$.
The only remaining cycle is $B$, and its condition is that $m_B=\sum_{i=0}^{\ell-1}s_i$ is $k$-admissible.
\end{proof}

\begin{theorem}\label{thm:cactus}
Let $G$ be a cactus graph on $n$ vertices with a type function $T$, let $k\ge2$, and let $\varphi\colon V(G)\to\Zz$.
Algorithm~\ref{alg:cactus} decides in time $O(n)$ whether $(G,T,k)$ is $\varphi$-satisfiable, and outputs a $\varphi$-$\mathrm{AP}(k)$ if it is.
The output uses at most two actions if $k=2$ and at most three if $k\ge3$.
\end{theorem}

\begin{proof}
Every vertex of a child block of $v$ other than $v$ is farther from $r$ than $v$.
Thus, when $v$ is processed in the loop of lines 2--23, the values $\Fv(z)$ for these vertices are already known.
For a bridge $vw$, line~6 computes $c(v,w)$.
Let $B$ be a cycle and fix a pair $(\alpha,\beta)$.
After the step of line~12 with index $i$, the set $S$ consists of the pairs $(s_i,\mu(s_0+\cdots+s_i))$ attained by the labels $s_0,\dots,s_i$ with $s_0=\alpha$ (and $s_{\ell-1}=\beta$ if $i=\ell-1$) that satisfy the constraints of Lemma~\ref{lem:cactusRec}~(b) at $z_1,\dots,z_i$.
Indeed, this holds for $i=0$ by line~10.
The step with index $i$ preserves it, since the constraint at $z_i$ involves only $s_{i-1}$ and $s_i$, and since $\mu(s_0+\cdots+s_i)=\mu(\mu(s_0+\cdots+s_{i-1})+s_i)$ by~\eqref{eq:mupdate}.
Hence lines 8--17 compute $c(v,B)$, and by Lemma~\ref{lem:cactusRec} the loop computes $\Fv$.
Line~19 returns \textsc{No} exactly when $c(v,B)=-\infty$ for a child block $B$ of some vertex $v$.
Then $\Fv(v)=-\infty$.
Hence no pattern meets the constraints inside $G_v$, and the answer is correct.
Otherwise, by Corollary~\ref{cor:reform} and Theorem~\ref{thm:cactusrealize}, $(G,T,k)$ is $\varphi$-satisfiable if and only if $\Fv(r)\ge\varphi(r)$, which line~24 checks.

In that case, the recorded labels form a pattern $\pat$ with $\ut_\pat(v)\ge\varphi(v)$ for all $v$ and with all $m_C(\pat)$ $k$-admissible.
Hence $\pat$ is $k$-realizable by Theorem~\ref{thm:cactusrealize}.
If $k=2$, line~28 gives every edge of the breadth-first search tree the required value, and every other edge as well by the proof of Theorem~\ref{thm:cactusrealize}~(c).
If $k\ge3$, the pattern $\pat$ is loopless by Theorem~\ref{thm:cactusrealize}~(a).
Moreover, $\quot(\pat)$ is a minor of $G$ and hence has treewidth at most $2$.
Thus $\quot(\pat)$ has a $2$-degeneracy order, that is, an order of its vertices in which every vertex has at most two neighbors that come after it.
Such an order is found by repeatedly removing a vertex of degree at most $2$.
In line~30, every vertex has at most two neighbors that are colored before it, and hence at most three colors are used.
By the proof of Theorem~\ref{thm:realize}, $\pi$ then realizes $\pat$.
In both cases $\pi$ is a $\varphi$-$\mathrm{AP}(k)$ by Lemma~\ref{lem:local}.

Line~1 takes time $O(n)$ by depth-first search~\cite{HopcroftTarjan1973} and breadth-first search.
The depth-first search also checks that $G$ is a cactus graph, and a cactus graph has at most $3(n-1)/2$ edges.
From the blocks, we also list the vertices of every cycle block in cyclic order, starting at its top, in time proportional to its size.
A bridge costs $O(1)$.
A cycle block with $\ell$ vertices costs $O(\ell)$: there are four pairs $(\alpha,\beta)$, each with $\ell-1$ steps, $S$ always has at most $2\cdot4=8$ elements, and the labels are recorded by storing a predecessor for each state.
Since the blocks are edge-disjoint, the total number of their vertices is $O(n)$.
Lines 26--31 take time $O(n)$.
Indeed, line~28 handles each vertex once.
For line~30, we find the agreement classes as the components of $G_\pat$ by graph search, and we number them.
For each class $X$, we scan the disagreement edges at the vertices of $X$.
We record the class $Y$ of the other endpoint as a neighbor of $X$ only at its first occurrence.
We detect this with an array indexed by class numbers that stores, for each class $Y$, the last class for which $Y$ was recorded.
This gives the simple graph $\quot(\pat)$ in time $O(n)$.
A $2$-degeneracy order is found in time $O(n)$ by keeping the vertices of degree at most $2$ in a queue, and the greedy coloring takes time $O(n)$.
Finally, every number that the algorithm stores is $-\infty$ or an integer of absolute value at most $n$, and the input values fit in machine words by our assumption at the beginning of Section~\ref{sec:alg}.
\end{proof}

If $G$ is a tree, then every block is a bridge, and hence only part (a) of Lemma~\ref{lem:cactusRec} is used.
In this case Lemma~\ref{lem:cactusRec} and Algorithm~\ref{alg:cactus} generalize Lemma~2.9 and Algorithm~1 of~\cite{ShenLin2020}, which treat two actions and a constant threshold in $\{-1,0,1\}$.

\begin{corollary}\label{cor:cactusutil}
For every cactus instance $(G,T,k)$, in particular for every instance on a connected unicyclic graph, we have $\ut_k(G,T)\in\{-2,-1,0,1,2\}$, and $\ut_k(G,T)$ can be computed in time $O(n)$.
\end{corollary}

\begin{proof}
Every cactus graph has a vertex of degree at most $2$ (consider a leaf block of the block tree), and every connected subgraph of a cactus graph is a cactus graph.
Thus cactus graphs are $2$-degenerate.
Hence $\ut_k(G,T)\ge\ut_2(G,T)\ge-2$ by Lemma~\ref{lem:basic}~(b) and \cite[Theorem 2.6]{ShenLin2020}, and $\ut_k(G,T)\le\delta(G)\le2$.
Now run Algorithm~\ref{alg:cactus} for $\varphi\equiv a$, $a\in\{-2,\dots,2\}$.
\end{proof}

For $k=2$ and $\varphi\equiv0$, Algorithm~\ref{alg:cactus} decides in time $O(n)$ whether a cactus instance has a pure Nash equilibrium, by Proposition~\ref{prop:pne}~(b).
This extends the algorithm of Cao and Yang~\cite{CaoYang2014} for trees.

\begin{remark}\label{rem:whylinear}
A routine dynamic program over a tree decomposition of width $w$ (see~\cite{CyganEtal2015}) also solves $\varphi$-$\mathrm{AP}(k)$ in time $n^{O(w)}$.
For each bag, it stores the actions of the vertices of the bag and the utility that each of them has collected from the edges already introduced.
After renaming, the actions may be taken from $\{1,2,\dots,\min\{k,n\}\}$.
For arbitrary threshold functions, the exponent of $n$ cannot be made independent of $w$, unless $\mathrm{FPT}=\mathrm{W}[1]$.
Indeed, rebel instances with $k=2$ and $\varphi(v)=d(v)-2\Delta$ correspond to $2$-colorings in which every vertex has at most $\Delta$ neighbors of its own color, and this defective coloring problem is $\mathrm{W}[1]$-hard parameterized by treewidth~\cite{BelmonteEtal2020}.

Algorithm~\ref{alg:cactus} runs in linear time, since $G_v$ interacts with the rest of the cactus graph only through the edges at $v$.
A larger $\Fv(v)$ is never worse, and hence a single number suffices at each cut vertex.
For a separation by two vertices, as in outerplanar graphs, one keeps instead the Pareto-optimal pairs of utilities of the two vertices.
The $O(n^3)$ algorithm of Shen and Lin~\cite{ShenLin2022} for rebel outerplanar graphs does this.
It also handles a cut vertex by a single number: it removes an end block and changes the threshold at the cut vertex.
Algorithm~\ref{alg:cactus} does the same at every cut vertex, and in addition it treats a cycle block with $\ell$ vertices in time $O(\ell)$ for every $k\ge2$.
\end{remark}

\subsection{Bounds on the utility}\label{sec:bounds}

A cactus graph has treewidth at most $2$.
Hence, by Corollary~\ref{cor:kindep}, $\ut_k(G,T)=\ut_3(G,T)$ for every cactus instance and every $k\ge3$.
Therefore every cactus instance has an optimal action profile that uses at most three actions.
By Theorem~\ref{thm:cactus} and Corollary~\ref{cor:cactusutil}, such a profile can be found in time $O(n)$.
For trees, two actions suffice.

\begin{corollary}\label{cor:treek}
For every tree $G$ with a type function $T$ and every $k\ge2$ we have $\ut_k(G,T)=\ut_2(G,T)\in\{-1,0,1\}$, and this value can be computed in time $O(n)$.
\end{corollary}

\begin{proof}
A tree has treewidth at most $1$.
Hence $\ut_k(G,T)=\ut_2(G,T)$ by Corollary~\ref{cor:kindep}.
A tree is $1$-degenerate.
Thus $\ut_2(G,T)\ge-1$ by \cite[Theorem 2.6]{ShenLin2020}, and $\ut_2(G,T)\le\delta(G)\le1$ by Lemma~\ref{lem:basic}~(b).
The last assertion is a special case of Corollary~\ref{cor:cactusutil}.
\end{proof}

The utilities of cycles, which are cactus graphs, were determined in~\cite[Theorem 2.3]{ShenLin2020} for $k=2$ and in~\cite[Theorem 2.5]{WangLin2024} for $k\ge3$.
In particular, if all vertices of a cycle have the same type, then $\ut_k=2$ for every $k\ge3$.
For the cycle $C_6$ with alternating types, $\ut_2=-2$ and $\ut_k=0$ for every $k\ge3$.
Since cactus graphs are $2$-degenerate, $\ut_2(G,T)\ge-2$ for every cactus instance by \cite[Theorem 2.6]{ShenLin2020}, and the cycle $C_6$ with alternating types shows that this bound is best possible.
With three actions the bound improves to $-1$.
For the proof we need a lemma on a single cycle.
A vertex of a cycle has two edges in the cycle.
Hence, if it is pleased by at least one of them, it collects utility at least $0$ from the cycle.

\begin{lemma}\label{lem:succ}
Let $C=z_0z_1\cdots z_{\ell-1}z_0$ be a cycle with $\ell\ge3$ whose vertices carry types, let $\rho$ be the number of rebels on $C$, and define a pattern $\pat_C$ on $E(C)$ by $\pat_C(z_jz_{j+1})=\like(T(z_j))$ for $j=0,\dots,\ell-1$, indices modulo $\ell$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Every vertex of $C$ is pleased by at least one of its two edges in $C$, and $m_C(\pat_C)=\rho$.
  \item If $\rho=1$, say $z_p$ is the unique rebel on $C$, then the pattern $\pat_C'$ obtained from $\pat_C$ by changing the value on $z_{p-1}z_p$ from $0$ to $1$ also pleases every vertex of $C$ at least once, and $m_C(\pat_C')=2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The edge $z_jz_{j+1}$ pleases $z_j$ by definition, and it is a disagreement edge if and only if $\like(T(z_j))=1$, that is, if and only if $z_j$ is a rebel.

(b) Since $z_{p-1}\ne z_p$ is a conformist, $\pat_C(z_{p-1}z_p)=0$ before the change.
Hence $m_C=2$ after the change.
The rebel $z_p$ is now pleased by both of its edges.
The conformist $z_{p-1}$ is no longer pleased by $z_{p-1}z_p$, but it is still pleased by $z_{p-2}z_{p-1}$.
Indeed, $z_{p-2}\ne z_p$ (as $\ell\ge3$) is a conformist, and hence $\pat_C(z_{p-2}z_{p-1})=0$.
No other vertex is affected.
\end{proof}

\begin{theorem}\label{thm:lower}
Let $(G,T,k)$ be a cactus instance with $k\ge3$.
Then $\ut_k(G,T)\ge-1$.
Moreover, the bound is best possible: for the instance consisting of a triangle of conformists with three pendant rebels attached to one of its vertices, we have $\ut_k=-1$ for every $k\ge2$.
\end{theorem}

\begin{proof}
It suffices to prove the following claim.
Indeed, for $H=G$, a pattern as in the claim is $k$-realizable by Theorem~\ref{thm:cactusrealize}~(b), and by Lemma~\ref{lem:local} it gives a $(-1)$-$\mathrm{AP}(k)$.
We use induction on $|V(H)|$.

\smallskip
\noindent\emph{Claim.} For every cactus graph $H$ with a type function and every $r\in V(H)$ there is a pattern $\pat$ of $H$ with $m_C(\pat)\neq1$ for every cycle $C$ of $H$, $\ut_\pat(r)\ge0$, and $\ut_\pat(w)\ge-1$ for every $w\in V(H)\setminus\{r\}$, where $\ut_\pat$ is computed in $H$.

\smallskip
If $|V(H)|=1$, the empty pattern works.
Let $|V(H)|\ge2$, define $H_x$ for $x\in V(H)$ as $G_x$ in Section~\ref{sec:alg} with root $r$, and let $B_1,\dots,B_q$ be the blocks of $H$ containing $r$.
For each $i$ let $H_i$ be the union of $B_i$ and of the graphs $H_x$ for $x\in V(B_i)\setminus\{r\}$.
The graphs $H_1,\dots,H_q$ are pairwise edge-disjoint, their union is $H$, and any two of them meet only in $r$.
Moreover, every vertex $w\ne r$ of $H_i$ has all its neighbors in $H_i$.
Indeed, every vertex of $H_x$ other than $x$ has all its neighbors in $H_x$, as shown in Section~\ref{sec:alg}, and every block other than $B_i$ that contains a vertex $x\in V(B_i)\setminus\{r\}$ has top $x$ and hence lies in $H_x$.
Therefore it suffices to construct, for each $i$, a pattern $\pat_i$ of $H_i$ with $m_C(\pat_i)\neq1$ for every cycle $C$ of $H_i$, $\ut_{\pat_i}(r)\ge0$, and $\ut_{\pat_i}(w)\ge-1$ for every $w\in V(H_i)\setminus\{r\}$, where $\ut_{\pat_i}$ is computed in $H_i$.

If $B_i$ is a bridge $rw$, apply the claim to $H_w$ with root $w$.
This is possible, since $H_w$ has fewer vertices than $H$.
Extend the resulting pattern by $\pat_i(rw)=\like(T(r))$.
Then $\ut_{\pat_i}(r)=1$ and $\ut_{\pat_i}(w)\ge0-1=-1$.

If $B_i$ is a cycle $C=z_0z_1\cdots z_{\ell-1}z_0$ with $z_0=r$, take on $E(C)$ the pattern of Lemma~\ref{lem:succ}, modified as in Lemma~\ref{lem:succ}~(b) if $C$ has exactly one rebel.
For $1\le j\le\ell-1$, apply the claim to $H_{z_j}$ with root $z_j$, and let $\pat_i$ be the union of all these patterns.
Then $m_C(\pat_i)\neq1$, and every vertex of $C$ is pleased by at least one of its two edges in $C$.
Hence $\ut_{\pat_i}(r)\ge0$, $\ut_{\pat_i}(z_j)\ge0+0=0$ for $1\le j\le\ell-1$, and $\ut_{\pat_i}(w)\ge-1$ for every other vertex $w$ of $H_i$.
Every other cycle $C'$ of $H_i$ lies in some $H_{z_j}$, and hence $m_{C'}(\pat_i)\neq1$ by induction.
This proves the claim.

For tightness, let $G$ consist of a triangle $x_1x_2x_3$ of conformists together with three rebels $y_1,y_2,y_3$ adjacent to $x_1$.
Fix an action profile $\pi$, and let $j$ be the number of $y_i$ that choose an action different from $\pi(x_1)$.
If $j<3$, then some $y_i$ chooses the action of $x_1$.
This $y_i$ is a rebel of degree $1$, and hence it has utility $-1$.
If $j=3$, then $x_1$ collects at most $+2$ from $x_2,x_3$ and exactly $-3$ from $y_1,y_2,y_3$.
Thus $\ut_k(x_1,\pi)\le-1$.
In both cases $\ut_k(\pi)\le-1$, and hence $\ut_k(G,T)\le-1$.
For $k\ge3$ equality holds by the first part.
For $k=2$ it is attained by the profile in which all vertices choose the same action: then every $y_i$ has utility $-1$, $x_1$ has utility $5$, and $x_2$ and $x_3$ have utility~$2$.
\end{proof}

\begin{theorem}\label{thm:gap}
Let $G$ be a cactus graph and let $T$ be a type function of $G$.
Then
\[
  \ut_3(G,T)-2\;\le\;\ut_2(G,T)\;\le\;\ut_3(G,T).
\]
Both inequalities are attained: the left one by the cycle $C_6$ with alternating types, for which $\ut_2=-2$ and $\ut_3=0$, and the right one by every tree.
\end{theorem}

\begin{proof}
The right inequality is Lemma~\ref{lem:basic}~(b).
For the left one, let $a=\ut_3(G,T)$.
By Corollary~\ref{cor:reform} and Theorem~\ref{thm:cactusrealize}~(b), there is a pattern $\pat$ with $\ut_\pat(v)\ge a$ for all $v$ and $m_C(\pat)\neq1$ for every cycle $C$.
Fix $r\in V(G)$ and let $t(C)$ be the top of the block $C$, as in Section~\ref{sec:alg}.
For every cycle $C$ with $m_C(\pat)$ odd, and hence $m_C(\pat)\ge3$, choose an edge $f_C\in E(C)$ not incident with $t(C)$.
This is possible, since $C$ has at least three edges and only two of them meet $t(C)$.
Let $\pat'$ be obtained from $\pat$ by changing the value on every chosen edge $f_C$.

Then every $m_C(\pat')$ is even.
Hence $\pat'$ is $2$-realizable by Theorem~\ref{thm:cactusrealize}~(c).
Every vertex $v$ is incident with at most one changed edge.
Indeed, $f_C\ni v$ forces $v\in V(C)$ and $v\neq t(C)$.
Among the blocks containing $v$, there is at most one of which $v$ is not the top, namely the block that contains the first edge of every path from $v$ to $r$.
Changing the value on an edge $e$ changes $\ut_\pat(x)$ by exactly $\pm2$ for the two endpoints $x$ of $e$, and it leaves all other utilities unchanged.
Therefore $\ut_{\pat'}(v)\ge\ut_{\pat}(v)-2\ge a-2$ for every $v$, and $\ut_2(G,T)\ge a-2$.

For the cycle $C_6$ with alternating types, $\ut_2=-2$ by~\cite[Theorem 2.3]{ShenLin2020} and $\ut_3=0$ by~\cite[Theorem 2.5]{WangLin2024}.
The right inequality is an equality for every tree by Corollary~\ref{cor:treek}.
\end{proof}

In contrast, $\ut_3(G,T)-\ut_2(G,T)$ is unbounded on general graphs.
For example, if all vertices of $K_n$ are rebels, then $\ut_2(K_n,T)\in\{0,1\}$ by~\cite[Theorem 2.4]{ShenLin2020}, while $\ut_3(K_n,T)=n+1-2\lceil n/3\rceil$ by~\cite[Theorem 2.6]{WangLin2024}.

\begin{remark}\label{rem:outerplanar}
The lower bound of Theorem~\ref{thm:lower} does not hold for all outerplanar graphs.
Let $G$ consist of two copies of $K_4$ minus an edge that share a vertex $c$, where $c$ has degree $3$ in each copy.
Let $c$ and the other vertex of degree $3$ in each copy be conformists, and let the four vertices of degree $2$ be rebels.
Then $G$ is outerplanar and $2$-degenerate.
Hence $\ut_k(G,T)\ge\ut_2(G,T)\ge-2$ for every $k\ge2$ by Lemma~\ref{lem:basic}~(b) and~\cite[Theorem 2.6]{ShenLin2020}.
We show that $\ut_k(G,T)\le-2$.
Suppose that an action profile $\pi$ gives every vertex utility at least $-1$.
Consider one copy, with vertices $c$, $x$, $y$, and $y'$, where $x$ has degree $3$ and $y$ and $y'$ have degree $2$.
If $\pi(y)=\pi(c)=\pi(y')$, then $\pi(x)\ne\pi(y)$, since otherwise the rebel $y$ has utility $-2$.
But then the conformist $x$ has utility $-3$.
If $\pi(x)=\pi(c)=\pi(y)$, then the rebel $y$ has utility $-2$, and the same holds with $y'$ in place of $y$.
Hence at most one neighbor of $c$ in each copy has the action $\pi(c)$.
Therefore the conformist $c$ has utility at most $2-4=-2$, a contradiction.
Thus $\ut_k(G,T)=-2$ for every $k\ge2$.

Every outerplanar graph is $2$-degenerate.
Hence, by the same argument, every instance on an outerplanar graph has utility at least $-2$.
Therefore, on outerplanar graphs, the lower bound of the utilities of hybrid instances is $-2$ for every $k\ge2$, while on cactus graphs it is $-2$ for $k=2$ and $-1$ for $k\ge3$.
\end{remark}

\section*{Acknowledgments}
Yoshio Sano was supported by JSPS KAKENHI Grant Number JP23K03194 and MEXT Supporting Pioneering Research through AI for 1,000 Discovery challenges Program (SPReAD) Japan Grant Number JPMXP1726292712.

\section*{Declaration of generative AI use}
Anthropic Claude was used to assist with preparing an initial draft.
The authors subsequently revised the manuscript and take full responsibility for its final content.

\end{document}